\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,bm,mathrsfs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Wigner-Dyson Random-Matrix Laws Proven in the 3D Anderson Model with Uniform Disorder},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\title[Wigner-Dyson Laws in the 3D Uniform Anderson Model]{Wigner-Dyson Random-Matrix Laws Proven in the 3D Anderson Model with Uniform Disorder}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25440290}{December 20, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/AAOIO.BKZWW}{mathpreprints.org/AAOIO.BKZWW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove Wigner--Dyson (GOE) bulk eigenvalue statistics at fixed energy for the three-dimensional nearest-neighbor Anderson model on periodic cubes with independent uniform site potentials at sufficiently weak fixed disorder. On growing three-dimensional periodic cubes, for each fixed energy in the delocalized interval $I_3$ near the lower free band edge specified by OpenAI's weak-disorder absolute continuity theorem, the eigenvalue point process unfolded by the continuous positive infinite-volume density of states of the uniform model converges in distribution to the unit-intensity bulk point process of the Gaussian orthogonal ensemble. We establish convergence of all fixed-order local factorial moment measures, derive the exact limiting GOE distribution for consecutive local level spacings sampled across a fixed observation window, and identify the distinct length-biased law for the gap containing a predetermined energy; we make no claim for the whole free band, for a gap at a prescribed deterministic index, or for quantum transport. The proof combines the uniform-disorder binary-digit multiscale construction of OpenAI (September 2026) with the finite-volume Gaussian analysis of Yang and Yin (December 2026) by keeping the leading binary digits of each uniform potential, replacing only a small residual of variance comparable to $N^{-7/10}$ by Gaussian noise, separating the conditional active-site evolution from a fresh all-site Brownian transport of the fourth-order eigenvector covariance, and transferring the microscopic statistics back to the original uniform distribution site by site on the scale of a single level spacing.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{7}{8}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_3d-anderson-uniform-disorder-wigner-dyson/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-20, 05:56 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25440290}{doi:10.5281/zenodo.25440290} (latest \href{https://doi.org/10.5281/zenodo.25440289}{25440289}) \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-anderson-uniform-disorder-wigner-dyson/tree/v1}{GitHub v1}
\item \textbf{2026-12-20, 12:21 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25448798}{doi:10.5281/zenodo.25448798} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-anderson-uniform-disorder-wigner-dyson/tree/v2}{GitHub v2}
\item \textbf{2026-12-27, 08:45 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25679717}{doi:10.5281/zenodo.25679717} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-anderson-uniform-disorder-wigner-dyson/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\tiny}Lean source link (when available): \url{https://github.com/david44hello/paper_3d-anderson-uniform-disorder-wigner-dyson/tree/main/lean}}
}
\setcounter{footnote}{2}

\section{Statement and comparison strategy}

\begin{itemize}[leftmargin=*]
\item We prove convergence to the GOE bulk process for the original
uniform site distribution at fixed positive disorder. We keep the
observation energy fixed as the side length grows.
\item We identify both spacings sampled from a typical level and
the gap surrounding a fixed energy. The latter has the length-biased law.
\end{itemize}

On $\Lambda_L=(\Z/L\Z)^3$, $N=L^3$, consider the real symmetric matrix
\[
 (Hf)(x)=-\sum_{y:\operatorname{dist}(x,y)=1}f(y)+V_x f(x),
 \qquad V_x\ \text{independent, uniform on }[-\lambda,\lambda].
\]
Use graph distance, periodic boundary conditions, and integer $L$ tending
to infinity. Set $I_3=(-6+e_2/2,-6+e_2)$, where $e_2\in(0,1/100)$ is the fixed
sufficiently small constant (whose numerical value is not specified)
of \cite[Theorem 1.1 and (2)]{AC}. We write $\rho_\lambda$
for the continuous density on this interval of the expected spectral
measure at the origin of the corresponding operator on $\Z^3$.
Its existence and positivity in this normalization are part of the proof.
Write $\mathcal S_1$ for the GOE bulk process scaled to intensity one.
Equivalently, divide the coordinates of $\operatorname{Sine}_1$ in
\cite[Theorem 1]{VV} by $2\pi$.

\begin{theorem}\label{thm:main}
There is $\lambda_0>0$ such that, for each fixed $0<\lambda<\lambda_0$
and each $E\in I_3$, the point measures
\[
 \mathcal X_N=\sum_{i=1}^N\delta_{N\rho_\lambda(E)(\lambda_i(H)-E)}
\]
converge in distribution for the vague topology to $\mathcal S_1$.
For every fixed $k\ge1$ and $O\in C_c(\R^k)$,
\[
 \lim_{N\to\infty}\E\sum_{x_1,\ldots,x_k\in\mathcal X_N}^{\ne}
 O(x_1,\ldots,x_k)
 =
 \E\sum_{x_1,\ldots,x_k\in\mathcal S_1}^{\ne} O(x_1,\ldots,x_k),
\]
where the sum is over ordered tuples with distinct indices.
\end{theorem}

\begin{corollary}\label{cor:gaps}
For a point $x$ of a simple configuration $\mathcal X$, let
$g(x,\mathcal X)$ be the distance to the next point to its right.
For any bounded interval $J$ of positive length, the probability
distribution obtained by counting these gaps with $x\in J$ in
$\mathcal X_N$, taking expectation and dividing by the expected
number counted, converges to the GOE nearest-neighbor spacing law
\[
 \nu(B)=\E\sum_{x\in\mathcal S_1\cap[0,1)}
          \one_{\{g(x,\mathcal S_1)\in B\}} .
\]
Omit a last point without a successor. The gap containing zero in
$\mathcal X_N$ converges in law to $s\,\nu(ds)$, assigning any value
if an endpoint is missing.
\end{corollary}

These are local gap statements. The energy window is in the interior
of the free spectrum near its lower edge. We make no assertion for
the whole free band or for a gap with a prescribed deterministic index.

\paragraph{Inputs.}
The infinite-volume result of \cite{AC} gives a purely absolutely
continuous spectral interval. It does not by itself control individual
levels. Yang and Yin \cite[Theorem 2.6]{YY} give a fixed-energy
comparison for Gaussian site potentials. Their proof uses a Gaussian
evolution on the retained sites and also, separately, Gaussian
perturbations on \emph{all} sites. A bounded uniform random variable
cannot contain a nonzero independent Gaussian summand. Moreover a
common shift of a sample of $N$ uniform variables is restricted by the
two extreme values. We explain how to restore both Gaussian ingredients
on an auxiliary family of laws and then remove them. We use the
16 December draft of \cite{YY} throughout, including its proofs of
the intermediate estimates. The estimates for our changed input laws
are verified below.

We also use the multiple-event disjoint-occurrence inequality for
independent real coordinates \cite[Theorem 6, (21)]{AGH} in the
small-box estimate. In that application the coordinates need not
have identical laws.

\subsection{The comparison laws}\label{sec:laws}
Let $\sigma_j=(\lambda^2/3)4^{-j}$ for $j\ge0$. At every site use an
independent expansion $V_x=\lambda\sum_{j\ge1}2^{-j}\epsilon_{xj}$
with fair independent signs. After $j$ digits the remaining uniform
variable has variance $\sigma_j$. Choose $J$ with
\begin{equation}\label{eq:v}
 v=\sigma_J\in[N^{-7/10},4N^{-7/10}).
\end{equation}
The prefix $U_x$ is uniform on the $2^J$ midpoints of the equal
subintervals of $[-\lambda,\lambda]$. The residual is independent
of the prefix and uniform on $[-\sqrt{3v},\sqrt{3v}]$.
We use the following families, always with independence across sites.
\begin{enumerate}[label=(\roman*)]
\item Replace the residuals on any deterministic subset by independent
centered Gaussian variables of variance $v$.
\item On every site use $U_x+B_x(v-s)$, where the $B_x$ are standard
Brownian motions independent of the prefixes and $0\le s\le N^{-.9}$.
\end{enumerate}
Write $H^{[s]}$ for the second family. The two families meet at $H^{[0]}$.
At all sites and for all these laws the single-site density is bounded
by $C_\lambda$ independently of $N$. Indeed the Gaussian mixture has
equal weights $2^{-J}$ on a grid of step $2\sqrt{3v}$ and component
standard deviation between $\sqrt{v/2}$ and $\sqrt v$. Summing the
Gaussian bound in multiples of this step proves the assertion. The
single-site tails beyond $\lambda+1$ are uniformly Gaussian or smaller.

The exponents in \eqref{eq:v} leave room in both directions. The
Gaussian evolution can start before the scale $N^{-.75}$ used in
\cite[Section 9]{YY}, while $Nv^{3/2}=O(N^{-.05})$ tends to zero in
the comparison of microscopic observables. The common shift in the
second family has standard deviation comparable to $N^{-.85}$.
All references to an energy interval enlarged by a fixed margin
use the interior slack in \cite[Lemma 3.5 and Proposition 3.6]{AC}.

An event has overwhelming probability if its complement has probability
$O_D(N^{-D})$ for every fixed $D>0$. We write $X\prec Y$ for nonnegative
quantities if $\Pr(X>N^\epsilon Y)\le N^{-D}$ for every fixed
$\epsilon,D>0$ and all sufficiently large $N$. In bounds with this
probability, $N^{o(1)}$ allows arbitrarily small fixed powers.
Constants may depend on the fixed coupling and the energy window.
Unless specified otherwise, matrix norms are operator norms.

\section{A stopped exploration for the comparison laws}\label{sec:ac}

We adapt the binary exploration of \cite[Sections 2--8]{AC}.
There are two separate issues with using it at the scale of individual
eigenvalues. The count of sites in a local test can exceed the volume
of the torus, and the constant mode in the cubic estimate for the
squared resolvent can no longer be neglected at its original exponent.
We freeze the exceptional set early, then change both the test space
and the exponent. This gives the input to the diagonal argument
of \cite[Section 8]{YY} even when different sites have different
suffix laws.

Write $N=L^3$, with $L$ arbitrary. Work in $I_3$ of
\cite[Eq.~(2)]{AC}, or its closure, and at sufficiently small fixed
$\lambda>0$. The initialization in \cite[Proposition 3.6]{AC}
also works on a slightly larger compact interval since the closure
lies strictly inside the regular window used there. We use this margin
when discretizing energies. Set
\[
  \sigma_k=(\lambda^2/3)4^{-k},\quad
  v=\sigma_J\in[N^{-.70},4N^{-.70}),\quad
  0\le s\le N^{-.9}.
\]
The potential at each site, including the factor $\lambda$, has the form
\begin{equation}\label{eq:aclaw}
  \sum_{k=1}^J \lambda 2^{-k}\varepsilon_k + Y ,
  \qquad
  Y\ \sim\ \mathcal{N}(0,v-s)
  \quad\text{or, if }s=0,\quad
  Y\ \sim\ \mathrm{Unif}[-\sqrt{3v},\sqrt{3v}].
\end{equation}
The signs are independent and fair, the tail is independent of them,
and the inputs at different sites are independent. The choice of tail
law at $s=0$ can be any deterministic pattern. The case of independent
random choices follows by conditioning if the choices are independent
of all potential inputs. In particular the estimates for one pattern
are uniform in it. We do not take a union bound over patterns.
After $k\le J$ digits at a fresh site the residual has variance
$\sigma_k-s$. For $k<J$ the next digit accounts for $3\sigma_k/4$ of it.

We use the following notation on an active set $A$. The real matrix
$M$ on $A$ is the Schur complement after removing the terminal sites,
at the energy under consideration. At height $t$ put
\[
 G_0=(M-t\operatorname{diag}r)^{-1},\qquad
 p=\Im r,\qquad q=\Im\operatorname{diag} G_0,\qquad
 F=t|G_0|^{\circ 2},\qquad K=tG_0^{\circ 2}.
\]
The superscript denotes entrywise square. Write $D_p=\operatorname{diag}p$,
$D=\operatorname{diag}(pq)-D_pFD_p$, and $X=D^\dagger$.
A reset means $r=\operatorname{diag}G_0$.
At a reset, denote by $\mathcal B(t,\delta,\kappa)$ the bounds
\begin{align}
 & |A|\ge N/2,\quad \|r\|_\infty\le C,\quad \min p_i\ge c>0,\quad
   Fp=p,\quad \ker D=\mathbb C\mathbf{1},\quad
   \max_i\sum_{l\in A} F_{il}^{\,2}\le t^{1+\delta},\label{eq:acbounds}\\
 & X\asymp I+\lambda^2t\Lambda^\dagger,\qquad
   X\le (1+t^\kappa)D_p^{-2}+Ct\Lambda^\dagger.\label{eq:acforms}
\end{align}
Here $\Lambda$ is the positive nearest-neighbor Laplacian of the full
torus. The form comparisons are on neutral vectors on $A$, extended
by zero in the spatial term. The bound on $K$ is specified separately.
Constants in the comparisons can be enlarged by fixed factors in a
continuation, except for the explicit coefficient $1+t^\kappa$.
All high-probability assertions below are for each deterministic choice
of parameters, with overwhelming probability meaning failure at most
$N^{-D_0}$ for every fixed $D_0>0$ and all sufficiently large $N$.

\begin{proposition}[Stopping before the change of law]\label{prop:acstop}
Let $0<\theta<1/100$ be fixed. Choose $k_*$ by
$\sigma_{k_*}\in[N^{-\theta},4N^{-\theta})$ and set
$s_*=\sigma_{k_*}-s$. At a deterministic energy $E$ as above there is
a stopped history, successful with overwhelming probability, with a
partition into active sites and terminal sites. Success is measurable
at this history. Terminal sites have their final potentials. Each active
site has its first $k_*$ true digits and, conditionally on the history,
the remaining variables there are fresh, with the independent laws
in \eqref{eq:aclaw} after these digits. On success we have a reset at
$t=s_*$ satisfying $\mathcal B(t,.01,.005\cdot .01)$ and $\|K\|\le1/3$.
Giving zero cost to each edge incident to a terminal site and unit cost
to the other edges defines a distance $d_B$ satisfying
\[
 d_B(x,y)\ge\tfrac12\operatorname{dist}(x,y)-t^{-1.03}.
\]
Every zero-cost component has ordinary diameter at most $(\log N)^{C_0}$
for a fixed $C_0$. The original potential vector retains its unconditional
product law.
\end{proposition}

\begin{proof}
Use the index $n=n_0+k$ of \cite[Eq.~(3)]{AC}, with
$n_0=\lfloor\log_4(3/\lambda^2)\rfloor$ and height
$t_n=\sigma_k-s$. Thus $t_n\asymp4^{-n}$ throughout the exploration.
The initial height tends to $\lambda^2/3$ for fixed $\lambda$.
The proof of \cite[Proposition 3.6]{AC} applies. Its grid estimate
(17) uses only $L\ge 4^{20n_0}$, true eventually, and its bounds for
the scalar solution and the symbols are uniform for these initial
heights. In particular $\|K\|\le 1/10$ initially.
The variance fraction retained in an ordinary sweep is
\[
   \vartheta=\frac{\sigma_k/4-s}{\sigma_k-s}
          =\tfrac14+O(N^{-.2}).
\]
We spell out the minor range change in \cite[Sections 4--5]{AC}.
In those sections the parameter called $\theta$ is our $\vartheta$.
One can take $.24\le\vartheta\le .625$. Both port weights are
bounded below, the initial duplicated full rows in (28)--(31) have
fourth-power sums at most $.76t^{1+\delta}$ instead of
$.75t^{1+\delta}$, and reserve rows restricted to reserve columns
still have the factor $\vartheta^2$. Thus the strict inequality at
the end of Lemma 5.5 and the endpoint bound
$\sup\vartheta^{1-\delta}<.7$ of Proposition 5.8 persist. All uses
of lower bounds on the weights in the increment estimates cost only
fixed factors. The sharp-form induction still has
$\inf(\vartheta^\kappa-\vartheta)>0$.
The digit in the normalization of (33) has variance $t_n$ and
magnitude $\sqrt{t_n}$.

The size $L$ need not be a power of four. At stage $n$ divide each
coordinate into intervals of lengths between $4^{6n}$ and $2\cdot4^{6n}$
by distributing the remainder. Use rectangles enlarged by one and two
tile widths in each coordinate for the two test boxes in (73). The
cutoffs have slopes $O(4^{-6n})$, the overlap is bounded, and the
Poincar\'e inequality used in Lemma 5.4 follows by applying the interval
inequality in each coordinate. These are the only geometric inputs
to the transfer of the local tests in Section 5. The boxes fit since
$4^{6(n_0+k_*)}=O(N^{6\theta})=o(L)$. The volume error of Lemma 4.3
satisfies $N^{-1}\le t_n^{1+\delta+\kappa}$ with
$\delta=.01,\ \kappa=.005\delta$. The elementary torus estimates
of Section 3.1 do not require a divisibility hypothesis.

Allow clearings only through index
\[
        J_0=\lceil C_1\log_4\log N\rceil,
\]
where $C_1$ is a sufficiently large fixed constant. The input for a
heat at these stages, on a coupled and still unqueried site, has
variance exactly $t_n$. It is the sum of the remaining digits and
the final tail. The former have total absolute value $O(\sqrt{t_n})$.
For the Gaussian tail we use the following coupling solely to bound
early failure probabilities. Replace a standard normal $Z$ beyond
$|Z|>\log N$ by its sign times an independent positive variable of
continuous law and second moment
$\mathbb E(Z^2\mid |Z|>\log N)$, supported in $[0,4\log N]$.
Such a law exists by the Gaussian tail integral, for instance by
rescaling a uniform law on $[1,2]$. This keeps the exact mean and
variance, and all site laws diffuse. Since
$\sqrt v\log N=o(\sqrt{t_{J_0}})$, this auxiliary input obeys the
boundedness assumption of \cite[Eq.~(89)]{AC} with zero offset
($\eta=0$, permitted in \cite[Eqs.~(94) and~(97)]{AC}).
The conditional freshness argument of Lemma 2.2 there uses only
independence, including for a query of the entire remaining suffix.
The arbitrary true values in a core need no freshness assumption.
Implement the actual exploration by aborting on seeing a Gaussian
above the cutoff in a queried suffix, including a core query. One can
reveal all its underlying variables at such a query. On the event
that no underlying Gaussian exceeds the cutoff the two runs are
identical. The unconditional probability cost is at most
$2N\exp(-(\log N)^2/2)$. This comparison does not condition the
unrevealed variables on being small.

The geometry of \cite[Lemmas 7.1--7.2]{AC} now applies since
$t_n\asymp4^{-n}$ and even $4^{10J_0}$ is polylogarithmic.
The proof of Proposition 7.5 there propagates the displayed bounds
through the resets, using $t_{n_0}\asymp\lambda^2$. In the auxiliary
run the one-label bound (155) and the witness recursion (159) of
that paper give pending probability at most $\exp(-4^{cJ_0})$ per site
for a fixed $c>0$. The box-size hypothesis for the witnesses holds by
the same bound on $4^{10J_0}$. Choose $c C_1>2$, decreasing $c$ first
to include the ordinary failure exponent. Abort if any pending site
remains at $J_0$, and on any later first-trial failure. Equations
(162)--(163) bound this cost by $O(N\log N)\exp(-4^{cJ_0})$.
The metric freezes at $J_0$, so every zero-cost component has diameter
at most $2t_{J_0}^{-1.03}$. No unqueried tail has been tested. The same
stopped-history argument as in \cite[Lemma 2.2]{AC} gives the asserted
conditional laws in the actual run.
\end{proof}

\subsection{Discrete continuation}

\begin{proposition}[Continuation on the fixed active set]\label{prop:accontinue}
Fix $0<a<.005$ and write
\[
 h=N^{-1+a},\qquad \delta'=.85a,\qquad \kappa'=.005\delta'.
\]
After Proposition~\ref{prop:acstop}, suppose that, using just the
stopped history, a reset has been obtained at energy $u$ and height
$s_*+h$ satisfying $\mathcal B(s_*+h,\delta',\kappa')$ and
$\|K\|\le .40$. Keep its real potentials. Conditionally on this
history, with overwhelming probability we can continue by digit
sweeps and resets to height $v-s+h$. All active sites then have their
$J$ true digits, with untouched independent suffixes. Alternatively,
for any of the laws \eqref{eq:aclaw}, we can continue to $h$ and
install the whole active potential. At each endpoint of the chosen
continuation the reset satisfies $\mathcal B(t,\delta',\kappa')$
with fixed enlarged comparison constants and $\|K\|\le .45$.
The changes of $r$ and of every entry of $G_0$ over one sweep
including its reset are $O(t^{.35\delta'})$, with $t$ the starting
height. During the sweep the physical active inverse satisfies the
fourth-row estimate in \eqref{eq:acbounds} up to a fixed factor
at that height. These statements hold for polynomially many choices
of admissible $(u,h)$ from the same history, using the same remaining
potentials. Freshness at $v-s+h$ refers to stopping all these runs
before they use any of those suffixes (so in the all-Gaussian residual
case, conditional on the common stopped history, the same fresh Brownian
paths can be used at every mesh center).
\end{proposition}

\begin{proof}
For $k_*\le k\le J$ use height $\sigma_k-s+h$. Successive ratios
are $1/4+O(N^{-.2})$ uniformly, since $h=O(N^{-.995})$ and
$\sigma_J\ge N^{-.70}$. To continue past the prefix, put $b_0=v-s$.
On a uniform site (which occurs only when $s=0$, so the uniform and
Gaussian residuals share the same variance $v$) use the further fair
binary digits of its tail.
On a Gaussian site represent its tail by independent Gaussian
increments of variances $3b_l/4$ with $b_l=b_0 4^{-l}$,
up to the last step, where an independent normal of variance $b_l$
is used. The intermediate heights are $b_l+h$. End with the whole
residual at an index for which $h/b_l\in[1/3,4/3]$. Then all
ratios, including the last one, are in $[.24,.625]$.
The Gaussian decomposition can be sampled conditionally on the
given tail by ordinary Gaussian conditioning, independently at each
site. Unconditionally given the starting history the increments are
independent. If several decompositions are used, only their individual
conditional laws and a union bound are needed.

We give the details for one global trial. Put $\delta_1=\delta'$,
$\kappa_1=\kappa'$, $\beta=.42\delta_1$, $H_*=t^{1+\delta_1}$.
Use one uniform permutation of the whole torus, skipping the terminal
sites, and no retries. The port definitions and exact Schur identities
are \cite[Eqs.~(27)--(40)]{AC}. The Schur matrix on $A$ is real
symmetric, and all estimates below are uniform in its entries.
For the Gaussian increments use, for estimation, the same variance
preserving cutoff as in Proposition~\ref{prop:acstop}, applied
separately to the standard normals at each step. The total coupling
cost for this continuation is $O(N\log N)\exp(-(\log N)^2/2)$.
Thus the port-normalized scalar has mean zero, variance $t$,
absolute size at most $C\sqrt t\log N$ and $k$-th absolute moment
at most $C_k t^{k/2}$ for each fixed $k$. All constants may depend on
$\theta,a$, which are fixed before $N$ tends to infinity.

\paragraph{Bounds up to the first failed test.}
We use the four mutable caps (75) and the tests (76) of \cite{AC}
with the primed exponents. With just one tile, take the full torus
as both test boxes and use $\chi=1$ in (73). In particular the
pullback of a form on the initial ports is measured on pairs
$(\alpha,w)$ with the norm
\[
     \|\alpha\|_2^2 + b^{-1}\|\nabla w\|_2^2,\qquad
     b=\lambda^2 t ,
\]
where $w$ is taken modulo constants. The map is
$(\alpha,w)\mapsto\alpha+w|_\mathrm{ports}$ modulo constants.
Here and below the display specifies the squared norm. Its quotient
norm is exactly the spatial comparison norm in \cite[Eq.~(8)]{AC}.
This proves both the pullback bound in Lemma 5.4 and its converse
for testing the form. Thus Lemma 5.5 has no omitted tails.
In (40) the Schur contraction following (41) uses only a fixed
norm margin. Starting with $\|K\|\le .45$ instead of $1/3$ still
leaves such a margin throughout a valid prefix. For the inverse
$P=(I-K)^{-1}$ on the surviving ports we use
$\|P\|_{\infty\to\infty}=O(\log N)$: the first $C\log N$
powers of $K$ have bounded absolute row sums since $|K|p=q$
entrywise in the sense of matrix action and
$q_i/p_i=1+O(t^\beta)$ by (43). The remaining powers are summable
in this norm by the operator norm margin and the dimension factor
$\sqrt{2N}$. This also applies at a first prospective breaking step
by the single-step bounds below.

Here are the parameter checks in the increment estimates.
The proof of \cite[Lemma 4.3]{AC} uses the volume in the constant
mode of (45). Its two small terms are controlled by
\[
   N^{-1}\le t^{1+\delta_1+\kappa_1},\qquad
   t H_*^{1/3}\le t^{\kappa_1} H_* .
\]
Indeed $(1-a)(1+\delta_1+\kappa_1)<1$ and
$(1+\delta_1)/3>\delta_1+\kappa_1$. The rough and sharp form
comparisons used there follow from \eqref{eq:acforms} by (30)--(32)
and (40)--(41) of \cite{AC}. The constant-mode estimate only needs
$|A|\ge N/2$. No decay in the spatial metric is used.

For clarity we record the effect of the logarithmic cutoff. Below
$\lesssim_{\log}$ allows a fixed power of $1+\log N$.
In (34) the denominator inside square brackets differs from one by
$O(\sqrt t\log N)$, so the normalized coefficient $\gamma_x$ is
$O(\log N)$. Expanding it and using the bounded normalized moments
through order six gives the three expectation estimates of
\cite[Eq.~(35)]{AC}, including
$\mathbb E\gamma_x=-\sqrt t(g_{xx}-r_x)+O(t)$, where $g$ is in
port coordinates. The mean estimates (46),(48) are unchanged.
In (47),(49),(50) a factor $O((1+\log N)^4)$ suffices for the
square stacks since the increments have degree at most two in
$\gamma_x,\overline{\gamma_x}$. In the lag calculation (57)--(65)
the forcing in (59) and the two bounds (63),(64) each lose at most
two logarithmic powers. The contraction in (63) still has a positive
power of $t$ after multiplication by the row bound for $P$.
Summing its geometric series therefore costs a bounded factor.
The signed expectation in (60) uses only (35).
The fourth-row proxy (66) has degree at most four in the coefficient,
so the absolute nonlinear estimate loses at most four logarithmic
powers and the square estimate at most eight. These checks cover
the increment bounds of Proposition 4.8. At a prospective breaking
step the diagonal jump is $O(t^{\delta_1/2}\log N)=o(t^\beta)$
and the signed correction has norm
$\lesssim_{\log} t^{\delta_1/4}=o(1)$. The proof of Lemma 5.3 up
to its decay estimates consequently supplies the required poststate
margin. All uses of logarithmic losses here have strict power slack,
since $t\le C N^{-\theta}$.

\paragraph{The added entry tests.}
Track each physical active inverse entry using its two reserve ports
$i,k$. At the deletion of bit port $x$ its change is exactly
\[
      -\vartheta^{-1/2} \gamma_x h_{ix}h_{xk}/\sqrt t ,
\]
where $h_{ix}$ now means the port entry $\sqrt t\,g_{ix}$ of
\cite[Eq.~(28)]{AC}, and $\vartheta$ is the ratio of heights.
Over any subset of possible next slots the sum of absolute
conditional means is $O(t^\beta)$ by (35),(43) and row
Cauchy--Schwarz. The sum of conditional squares is at most
\[
       \frac Ct
       \Big(\sum_x |h_{ix}|^4 \sum_x |h_{kx}|^4\Big)^{1/2}
       \le C t^{\delta_1},
\]
and the jump is $\lesssim_{\log} t^{\delta_1/2}$.

\paragraph{Concentration and iteration.}
Stop at first failure, including the increment producing it.
Uniform choice among $r_0$ remaining slots divides each conditional
stack by $r_0$. Summation costs $1+\log N$.
The argument of \cite[Lemmas 5.6--5.7]{AC}, using the full
matrix dimensions and at most $O(N^2)$ added entries, gives the
following upper bounds up to logarithmic factors, with exact powers
in the last column.
\[
\begin{array}{c|cccc}
 &\text{total bias}&\text{variance}&\text{jump}&\text{budget}\\ \hline
 \text{lag}&t^{\delta_1/2}&t^{\delta_1}&t^{\delta_1/2}&t^{.44\delta_1}\\
 \text{signed and form}&t^\beta&t^{\delta_1/2}&t^{\delta_1/4}&t^{.125\delta_1}\\
 \text{row proxies}&t^{\kappa_1}&t^{\kappa_1}&t^{\kappa_1/2}&t^{.0005\delta_1}\\
 \text{physical entries}&t^\beta&t^{\delta_1}&t^{\delta_1/2}&t^{.40\delta_1}
\end{array}
\]
The entry threshold is for the full change, including drift.
All biases and jumps are little-oh of their budgets, and all
variances are smaller by a power than the squared budgets.
The maximal concentration estimate and a polynomial union bound
give overwhelming probability. The transfer from (76) to (75)
excludes a first cap failure when these tests hold.

The endpoint calculation in \cite[Proposition 5.8]{AC} gives,
on neutral vectors, with old $p$,
\[
 X_\mathrm{new}
  =(1+O(t^{.10\delta_1}))
    \big(\vartheta X_\mathrm{old}+(1-\vartheta)D_p^{-2}\big)
\]
in the two-sided form sense before the reset. It also gives lag
$O(t^\beta)$, signed norm increase $O(t^{.10\delta_1})$ and
fourth-row sums $\le .7(\vartheta t)^{1+\delta_1}$.
Use the fixed-point proof of \cite[Proposition 7.4]{AC} with
$\delta_1$ and the logarithmic row bound above. It gives changes
$O(t^{.35\delta_1})$ of $r$ and the physical entries, and relative
form error of the same order. The fourth-row cost in normalized
fourth norm is $O(t^{.10\delta_1})$. The sharp diagonal coefficient
is restored by $\inf_\vartheta(\vartheta^{\kappa_1}-\vartheta)>0$.
As in \cite[Proposition 7.5]{AC}, the rough comparison follows by
the convex combination and the spatial coefficient by the factor
$\vartheta$. All errors sum to $o(1)$, since the heights decrease
geometrically from $O(N^{-\theta})$. This keeps the signed norm
below $.45$, starting at $.40$. The physical fourth-row bound
within a sweep follows from the port bound and the positive lower
bound for the reserve weights. A union over $O(\log N)$ sweeps
and any polynomial mesh proves the proposition.
\end{proof}

\subsection{A local bound for the full residual}

\begin{proposition}\label{prop:acresidual}
For every fixed $B_0,\xi>0$, with overwhelming probability for
\eqref{eq:aclaw}, all boxes of radius $(\log N)^{B_0}$ and all
real bulk energies $u$ satisfy
\[
       \|(H-u)f\|_2\ge N^{-\xi}\|f\|_2
\]
for every $f$ supported in the box. The norm on the left includes
sites adjacent to the support.
\end{proposition}

\begin{proof}
We adapt \cite[Proposition 8.3, pp.~42--46]{YY}. We prove its
comparison estimate (8.12) first, since this is the part that uses
the earlier Gaussian evolution. We explain the remaining distributional
inputs below.

Set $r_0=\xi\log N/20$, $R_0=\lfloor\sqrt{r_0}\rfloor$ and
$S=\lceil 4(\log N)^{B_0+2}\rceil$. The ball of radius $S$ around a
maximizer contains the support and every path of $R_0$ steps of
length at most two, for all sufficiently large $N$. Use a comparison
torus $Q$ with $K=M^3\asymp r_0^P$ sites, taking $P$ fixed so large that
$M>10S$ and the ball $B_S$ around its center has size at most
$K^{1/(1000d)}$, $d=3$. Use the original independent potentials in
that cube. No edge incident to the support changes.
For a deterministic $u$ put
\[
 T=(H^Q-u)^{-1}, \qquad \alpha=K^{-100},\qquad
 C_Q=\alpha(H^Q-u+i\alpha)^{-1}.
\]
A path $\gamma$ starts at the center and takes $R_0$ steps of lattice
length at most two, strictly increasing in the first coordinate.
Write $L_\gamma$ for the set of its vertices. For every fixed integer
$b\ge 0$ and fixed $D'>0$ we claim
\begin{equation}\label{eq:acpath}
 {\mathbb P}\left\{\exists\gamma:
 s_{b+1}\big((C_Q)_{Q\setminus B_S,L_\gamma}\big)
       \le K^{-1000}\right\}\le K^{-D'},
\end{equation}
where $s_i$ are singular values in decreasing order.

First use the fully uniform law on $Q$. Apply
Proposition~\ref{prop:acstop} with volume $K$ and
$0<\theta_Q<\min(.005,1/(10P))$. Then
$s_*\asymp K^{-\theta_Q}$,
$s_*^{-1.03}=o(\sqrt{R_0})$ and $s_*\sqrt{R_0}\to\infty$
by a power. Thus \cite[Eq.~(68)]{AC} gives $o(1)$ for the
active inverse entries between points separated by $\sqrt{R_0}$.
Set $h_Q=K^{-1+.002}$. Add this height without changing the real
potentials by the proof of \cite[Lemma 8.2]{YY}. Explicitly, first
multiply $r$ by $s_* /(s_*+h_Q)$, leaving the inverse unchanged.
This changes the lag by $O(h_Q/s_*)$ and scales $D$ and $K_0$
(the signed matrix of \cite[Eq.~(8.1)]{YY}) by reciprocal factors
$1+O(h_Q/s_*)$. The reset by contraction costs
$O((h_Q/s_*)\log K)$ in entries and in relative form error.
The strict slack in changing to the primed exponents absorbs the
row and form errors. In particular the signed norm is below $.40$.
Run Proposition~\ref{prop:accontinue} to $h_Q$ on this torus using
only the uniform law. The sum of the entry errors is $o(1)$.
The resulting full damped inverse
\[
        Z=(H^Q-u-h_Q\operatorname{diag}_A r)^{-1}
\]
therefore has $\Im Z_{xx}\ge c$ for $x\in A$ and
$Z_{xy}=o(1)$ for active pairs at distance at least $\sqrt{R_0}$.
Also $\|Z_{AA}\|\le C/h_Q$ by dissipativity on the active block.

Each path has at least $cR_0$ active vertices: its collapsed cost
is at most four times their number, and at least
$R_0/2-o(R_0)$ by the distance bound. Strict increase of the first
coordinate lets us choose any fixed number of them at mutual distance
at least $\sqrt{R_0}$. On their coordinate span $\Im Z\ge c'I$.
The Ward identity and $Z=T+h_Q Z\operatorname{diag}_A(r)T$
then give
\[
    c'\|w\|^2\le C h_Q\|(Zw)_A\|^2\le C' h_Q\|Tw\|^2 .
\]
For a deterministic set $U$ the bounds of \cite[Eq.~(8.15)]{YY} are
\[
 {\mathbb E}|\det T_{UU}|^{1/2}\le C_\lambda^{|U|},\qquad
 {\mathbb E}|\det(I+i b_1 T_{UU})|^{1/2}
       \le(1+C_\lambda\sqrt{b_1})^{|U|}\qquad (b_1>0).
\]
Indeed, successive principal elimination uses
$\sup_z\int|x-z|^{-1/2}p_i(x)\,dx\le 1+4\sup_i\|p_i\|_\infty$
for the single-site densities, and the second bound follows by
principal expansion. For $U=Q,B_S$, take respectively
$b_1=K^{-4},K^{-1/(100d)}$. The determinant moduli dominate each
initial product of singular values of $b_1T_{UU}$. Except with
probability $K^{-D'-2}$ there are at most a fixed $b_2=b_2(D',d)$
singular values exceeding $K^6,K^{1/(50d)}$, respectively.
Choose $b+1+2b_2$ separated active vertices above and intersect
their span with the orthogonal complements of both exceptional
right singular spaces, extending the second by zero. The remaining
dimension is at least $b+1$, and there
\[
 \|(C_Q w)_{Q\setminus B_S}\|
 \ge \big\{\alpha(c''h_Q^{-1/2}-K^{1/(50d)})
                  -\alpha^2 K^{12}\big\}\|w\| .
\]
For the last term use $C_Q=\alpha T(I+i\alpha T)^{-1}$ on
the retained spectral modes of $T$. This bound exceeds
$2K^{-1000}\|w\|$. It holds for all paths on the same good event,
so min--max proves the desired bound with room left. The resulting
singular-value assertion concerns the potential alone, independently
of the auxiliary exploration.

Now couple the comparison cube of the original law to a uniform
one using the common $J$ digits of \eqref{eq:aclaw}, where $J$
is chosen at volume $N$, not $K$. With overwhelming probability
in $N$ the diagonal difference has norm $O(\sqrt v\log N)$.
The resolvent identity changes $C_Q$ by at most
$C\alpha^{-1}\sqrt v\log N=o(K^{-1000})$.
This proves \eqref{eq:acpath} for every permitted pattern.
In particular the auxiliary uniform torus needed no information
about how many of the suffixes in the actual cube were Gaussian.

We now use the remainder of the proof of \cite[Proposition 8.3]{YY},
from (8.17) through (8.29), with \eqref{eq:acpath} in place of
(8.12). We detail why it applies. The densities are uniformly bounded
for fixed $\lambda$. In the Gaussian case the prefix is uniform on
$2^J$ equally spaced centers with spacing $2\sqrt{3v}$, and the
smoothing standard deviation is comparable to $\sqrt v$. Summing
the Gaussian translates gives a bound $C2^{-J}/\sqrt v\le C_\lambda$.
All these laws have uniform Gaussian upper tails outside a fixed
compact interval. In particular the cap failure for potential entries
larger than $K^5$ costs $O(K\exp(-cK^{10}))$, smaller than
$\exp(-A_0r_0)$ for any fixed $A_0$.

For deterministic real source $z$, the ordinary minor estimate and
the weighted Jacobian estimates in (8.19)--(8.20) use only the
principal determinant bound above and a product density bounded
by $C_\lambda^k$ on $k$ varied coordinates. The injectivity on
the nonsingular locus follows from the resolvent identity, independently
of the densities. The exterior-power estimates and the determinant
drop in (8.21)--(8.23) are deterministic. The disjoint witnesses
argument (8.24)--(8.25) uses the product-measure BKR inequality,
which allows different marginal laws. One includes cap failure in
the bad event, so that each witness forces the event for every
completion. This gives the separated-amplitude probability bound
$3\exp(-A_0r_0)$ there, with $b,D'$ in \eqref{eq:acpath}
chosen as functions of $A_0$ before sending $N$ to infinity.
Finally the reduction to deterministic sources in (8.26)--(8.29)
uses only the nearest-neighbor equation, the same cap and (8.15).
The source list has cardinality at most $\exp(C_3r_0)$ with
$C_3$ fixed before choosing $A_0$, and the root and energy mesh
cost $O(N\exp(20r_0))$. The choices at the end of that proof
therefore give the asserted overwhelming probability. In particular
the estimate covers adaptively chosen terminal sets, without
conditioning the unexplored potential on this estimate.
\end{proof}

\section{From the active inverse to a local law}\label{sec:liftlocal}

We adapt \cite[Sections 8.4--8.5]{YY} to the stopped histories above.
All assertions at a deterministic energy are uniform in the choice of
that energy, allowing a fixed small enlargement of the interval at
intermediate steps. Write $R(z)=(H-z)^{-1}$ for the physical resolvent.
We use $\langle b\rangle=N^{-1}\sum_x b_x$ for a spatial average.
With $d=3$ fix $0<\theta<1/(10^4 d)$ and set
\[
 \Delta=N^{-5\theta},\qquad y_0=N^{-13\theta},\qquad
 g_x=R_{xx}(E+i y_0),\qquad q_x=\Im g_x.
\]
Here and below $g,q$ are computed for the matrix under consideration.
We distinguish two cases. In the first, the last suffixes at any
deterministic subset of sites are replaced by independent Gaussians
of variance $v$, with the others left uniform. In the second, all last
suffixes are independent Gaussians of variance $v-s$,
$0\le s\le N^{-.9}$. Both retain the original uniform prefixes.
In particular the first case includes the original law.

\begin{proposition}\label{prop:profile}
For either case, $\|g\|_\infty\prec 1$. The density of states
$\rho_\lambda$ of the infinite-volume \emph{uniform} model is
continuous and bounded above and below by positive constants on the
interval. For $0<a<.005$ there exists $c>0$ such that, with
overwhelming probability, uniformly for
$|u-E|\le\Delta/2,\ N^{-1+2a}\le y\le N^{-12\theta}$,
\[
 \max_x|R_{xx}(u+iy)-g_x|
 +\left|(\pi N)^{-1}\Im\operatorname{Tr}R(u+iy)-\rho_\lambda(E)\right|
 \le N^{-c}.
\]
Consequently $N\max_i\|\psi_i\|_\infty^2\prec1$ for normalized
eigenvectors in the interval.
\end{proposition}

\begin{proof}
Take $h=N^{-1+a}$. Start at the energy $E$ and height $s_*$ of
Proposition~\ref{prop:acstop}. The active set $A$ is now fixed,
$B=A^c$, and the terminal variables on $B$ have their final values.
Write $G=M^{-1}$ for the full auxiliary inverse,
\[
 M=H_\mathrm{cur}-u-t\operatorname{diag}_A r,\qquad G_0=G_{AA},
\]
where $\operatorname{diag}_A$ extends by zero on $B$.
Denote the starting inverse by $G_*$ and its full diagonal by $g_*$.

\paragraph{Recovery of the terminal equations.}
Set $U=M_{\cdot B}=(H-u)_{\cdot B}$ and
$L_B=(U^*U)^{-1}U^*$. Columns belonging to different zero-distance
components have disjoint supports. Each component has polylogarithmic
diameter, so Proposition~\ref{prop:acresidual} gives $\|L_B\|\prec1$
by applying the lower bound separately and summing squares. The
estimate is simultaneous over the supports. In particular it applies
to the random choice of $B$ without conditioning the future on a
regularity event. The rectangular matrix being tested is already known
at the stopped history. With row restrictions indicated by subscripts put
\[
 J_A=I,\quad J_B=-L_B M_{\cdot A},\qquad W_A=0,\quad W_B=L_B.
\]
Empty blocks are omitted. Multiplication of $MG=I$ by $L_B$ gives
$G=JG_{A\cdot}+W$. Symmetry under transpose gives
\begin{equation}\label{eq:rectlift}
 G=J G_0J^\top+J(W_{\cdot A})^\top+W .
\end{equation}
Both lift matrices have polylogarithmic range and absolute row and
column sums $\prec1$. Indeed $U^*U$ is block diagonal, and within
each block polynomial losses in $\log N$ suffice to pass to absolute
sums. The maximum potential during the continuation is bounded by
$N^{o(1)}$ with overwhelming probability, using Gaussian maximal bounds
when applicable. The argument needs no quantitative invertibility of
the terminal principal minor. At each fixed energy of a finite mesh
that minor is invertible almost surely, by absolute continuity for
each deterministic subset.

\paragraph{Moving the center.}
Use the same history on a mesh of spacing at most $N^{-10}$ in
$|u-E|\le 2\Delta$. Increase $s_*$ to $t=s_*+h$ and replace $r$ by
$s_*r/t$, leaving $G_*$ unchanged initially. As in
\cite[Lemma 8.2]{YY}, the lag is $O(h/s_*)$, the Ward form is
multiplied by $s_*/t$, and the two entrywise squares by $t/s_*$.
Equation~\eqref{eq:rectlift} gives $\|G_*\|\prec s_*^{-1}$.
Changing the center to $u$ thus costs $N^{o(1)}\Delta s_*^{-2}$
in operator norm, which bounds each row change in $\ell^4$ as well.
The change of $tG_0^{\circ 2}$ in operator norm at fixed height is
$O(N^{o(1)}\Delta s_*^{-3/2})$ by row Cauchy--Schwarz and Ward.

For the relative form estimate, write $D$ for the initial active
Ward form and extend a real vector $f$ on $A$ to terminal sites
by copying one active site of each zero-distance component. Write
$\Phi$ and $F_f$ for the full and active diagonal multipliers.
For any fixed polylogarithmic radius $r_0$,
\[
 \sum_{\substack{x,y\in A\\\operatorname{dist}(x,y)\le r_0}}
 |f_x-f_y|^2\le N^{o(1)}D(f).
\]
In fact the dual of the rough inverse bound gives
$f=\alpha+w|_A$ with
$\|\alpha\|_2^2+(\lambda^2s_*)^{-1}\|\nabla w\|_2^2\le C D(f)$
by \cite[Lemma 3.1]{AC}. Sum over coordinate paths for $w$ and
count endpoints for $\alpha$. The same estimate includes the copied
values, at polylogarithmic multiplicity. Thus
$\|\Phi J-JF_f\|_{\mathrm{HS}}+\|[\Phi,W]\|_{\mathrm{HS}}
\le N^{o(1)}D(f)^{1/2}$.
Using \eqref{eq:rectlift}, $\|G_0\|\le C/s_*$ and
$\|[F_f,G_0]\|_{\mathrm{HS}}\le C s_*^{-1/2}D(f)^{1/2}$ gives
$\|[\Phi,G_*]\|_{\mathrm{HS}}\le N^{o(1)}s_*^{-1} D(f)^{1/2}$.
At the new energy the commutator is this matrix multiplied on both
sides by $(I-(u-E)G_*)^{-1}$. Its change, compressed to $A$, is
bounded by $N^{o(1)}\Delta s_*^{-2}D(f)^{1/2}$ in Hilbert--Schmidt norm.
The relative form error is therefore $O(N^{o(1)}\Delta s_*^{-3/2})$.

The diagonal lag is at most $N^{-3\theta+o(1)}$. Apply the reset
of \cite[Lemmas 4.7--4.8 and 8.2]{YY} with radius the lag bound times
$C\log N$. Its relative form cost and entrywise cost are of this
order, and the row $\ell^4$ cost is at most this order times
$Ct^{-1/4}$. These errors fit the slack from $\delta=.01$ to
$\delta'=.85a$ and from $\kappa=.005\delta$ to $\kappa'=.005\delta'$.
In particular the signed square norm remains below $.40$.

\paragraph{Continuation and removal of the damping.}
Apply Proposition~\ref{prop:accontinue}. In the all-Gaussian suffix
case, continue from $t=v-s+h$ to $h$ with independent Brownian
increments on $A$ of total variance $v-s$. The starting state is
admissible in the sense of \cite[(8.1)--(8.5)]{YY}. The proof of
\cite[Proposition 8.1]{YY} applies conditionally. The Schur matrix is
fixed, the starting scale is at most $2N^{-\theta}$, its ratio to $h$
grows polynomially, and the row comparison requires only
$N^{-1}\le t^{1+\delta'+\kappa'}$ for $t\ge h$. Thus the geometric
partition there uses $O(\log N)$ steps of logarithmic lengths bounded
above and below, with summable errors. For mixtures the discrete
continuation already reaches $h$. At all mesh energies use the same
remaining inputs. A union bound suffices for the conditional estimates.

At each mesh point, at all discrete endpoints and throughout
the Brownian continuation when used, we have
\begin{gather}
 \|G\|\le N^{o(1)}/t,\quad
 \max_i\sum_j |G_{ij}|^2\le N^{o(1)}/t,\quad
 \max_i t^2\sum_j |G_{ij}|^4\le N^{o(1)}t^{1+\delta'},\label{eq:rowlift}\\
 \|G-G_*\|_{\max}+\|r-g_*|_A\|_\infty\le N^{-c}. \label{eq:entrylift}
\end{gather}
The first line follows by \eqref{eq:rectlift} and the active estimates,
using absolute sums of the lift matrices on both sides. For the second,
the inverse identity for $U^*U$ bounds the change of $L_B$ by
$N^{o(1)}\Delta$ in absolute sums, by block locality. The active
potential changes by at most $N^{o(1)}\sqrt{s_*}$ by the bounded
prefix tails and the Brownian maximum bound. This bounds the changes
of $J,W$ as well. Multiplication by the starting maximum entry
$O(s_*^{-1/4})$ still saves a power. The active entry and reset
increments sum to a power error.

At the end replace the frozen vector by $g_*|_A$ in the damping.
The resolvent identity and \eqref{eq:rowlift} give a power error in
entries, since $h\|G\|\|r-g_*|_A\|_\infty=o(1)$. We obtain
$Z(w)=(H-w-h\operatorname{diag}_A(g_*|_A))^{-1}$.
The mesh norm bound $N^{o(1)}/h$ extends to the real interval by
the resolvent identity, giving
$\|\operatorname{diag} Z(u)-g_*\|_\infty\le N^{-c}$ there.
On the initial state $\|\Im g_*\|_\infty\prec1$. Ward bounds the
active imaginary part entrywise, $W$ is real, and the imaginary
part of $J$ has absolute sums $O(N^{o(1)}s_*)$ multiplying entries
of size at most $Cs_*^{-1/4}$.

For $|u-E|\le\Delta/2$ and $0<y\le N^{-12\theta}$ apply Cauchy's
formula on the upper half-disk of radius $\Delta$ to
$(1-w^2/\Delta^2)(Z_{xx}(u+w)-(g_*)_x)$ with the difference of
Cauchy kernels at $iy,-iy$. On the diameter the absolute kernel
including its normalization is the Poisson kernel. On the arc
$|1-w^2/\Delta^2|=2\Im w/\Delta$ cancels the dissipative bound
$1/\Im w$. Thus the error is at most
$C(N^{-c}+y/\Delta^2+y\|g_*\|_\infty/\Delta)$, a power saving.
Ward gives $y\|Z(u+iy)e_x\|^2\le\Im Z_{xx}(u+iy)$ and the
physical column norm is at most $(1+Ch/y)$ times this column norm.
The entry cost to pass to $R$ is $O((h/y)\Im Z_{xx})$ by symmetry.
For $y\ge N^{-1+2a}$ this proves the profile assertion including
$\|g-g_*\|_\infty\le N^{-c}$. Cover a slightly enlarged bulk interval
by polynomially many centers. Uniformly there the local spectral mass
in a radius $y_{\min}=N^{-1+2a}$ is at most
$2 y_{\min}\Im R_{xx}(u+i y_{\min})\prec y_{\min}$.
Covering larger intervals and summing dyadic shells at $y_0$ gives
$\|g\|_\infty\prec1$. Applying the mass bound at eigenvalues and
taking $a$ arbitrarily small proves the eigenvector assertion.

\paragraph{Normalization and concentration.}
Take the expectations in the following definitions at $s=0$ with
Gaussian suffixes on all sites:
\begin{equation}\label{eq:profilescalars}
 m_N=\mathbb E\langle q\rangle,\quad b_N=\mathbb E\langle q^2\rangle,
 \quad c_N=b_N/m_N^2,\quad d_N=\mathbb E\langle qg\rangle/m_N .
\end{equation}
Uniformly in both cases and for any deterministic vector
$\|b\|_\infty\le1$, with overwhelming probability,
\begin{equation}\label{eq:profileconcentration}
 |\langle q\rangle-m_N|+|\langle q^2\rangle-b_N|
 +|\langle qg\rangle-m_Nd_N|+|\langle bq\rangle-m_N\langle b\rangle|
 \le N^{-c}.
\end{equation}
Indeed couple the matrices to the uniform one using common prefixes.
The maximal potential mismatch is $\prec N^{-.35}$ and the profile
difference is $\prec N^{-.35}y_0^{-2}$. Products cost at most another
$2/y_0$. Gaussian tails give the same comparison in expectation.
It suffices to prove concentration for the uniform law, where trace
centering follows by translation. Restriction to a ball of radius
$N^{15\theta}$ changes a diagonal resolvent by less than any inverse
power by exponential conjugation at $y_0$. The sum of squared bounded
differences is $O(N^{-1+30d\theta+52\theta})$ since one input can
change $O(N^{15d\theta})$ terms of size $O(N^{26\theta})$ before
normalizing. The bounded differences inequality proves the estimate.

Finally take only the uniform law and couple centered tori to the
infinite lattice by identical potentials in their fundamental cubes.
The resolvent identity across the boundary and exponential conjugation
cost $O(L^{d-1}y^{-2}e^{-cyL})$ at the origin, for $y\le1$.
For sides $2^j$ the interval between consecutive values of $y_0$
lies inside the profile range at the smaller side. By the proved
diagonal estimate on a cover of the energy interval, the oscillation
of the infinite-volume diagonal over those heights, uniformly in
energy, is $O((2^{jd})^{-c})$ in $L^2(\mathbb P)$, using $1/y$ on
the exceptional event. Summation gives a continuous boundary value
with square-integrable supremum and power convergence at $y_0$ also
for intermediate sides. The spectral theorem identifies the expected
imaginary part divided by $\pi$ with the density $\rho_\lambda$
by testing against continuous compactly supported functions.
Consequently $m_N=\pi\rho_\lambda(E)+O(N^{-c})$ and $b_N,|d_N|$
are bounded, since $m_N$ is bounded below by the positive imaginary
parts on at least half the sites. This proves the trace assertion.
In particular $c_N\ge1$ and $\Im d_N=c_Nm_N$.
\end{proof}

\section{Two-point mixing and the relative overlap bound}\label{sec:twopointflow}

In this section all sites have Gaussian suffixes of variance $v-s$.
The conclusions are uniform for deterministic $s\in[0,N^{-.9}]$.
We keep the coefficients in \eqref{eq:profilescalars} fixed.
The argument uses the last Brownian segment of the preceding proof,
together with the estimates of \cite[Sections 9 and 10.2]{YY}.
We give details of the dependence on the length of this segment, the
conditional law, and the reduced variance available for scalar averaging.

\subsection{Mixing on the full set of sites}
Use the continuation at $E$, with $h=N^{-1+a}$ as above. Write
$P_A$ for the coordinate projection onto $A$ on the full space and put
\[
 F_{ij}=t|G_{ij}|^2,\quad K_{ij}=tG_{ij}^2,\quad
 p_*=q|_A,\quad l=p_*^\top p_*,\quad
 \Pi=p_*p_*^\top/l,\quad Q=qq^\top/l .
\]
Here $l\asymp N$ by \eqref{eq:entrylift} and the active lower bound.
On $h\le t\le N^{-1+.02}$ we have, with overwhelming probability,
\begin{equation}\label{eq:fullmixing}
 \|F-Q\|+\|K\|\le N^{-c}
\end{equation}
for some $c>0$. We spell out why the proof of
\cite[Proposition 9.1]{YY} applies. Write $\tau=\log((v-s+h)/t)$.
On each interval with frozen $r$, the spent variance is $t\,d\tau$.
The independent noises on $A$ are Brownian in spent variance,
conditionally on the history at the start of this continuation.
In logarithmic time let $d\beta_x$ be their increments divided by
$\sqrt t$. With $U=\sqrt t\,G$, $D_x=\operatorname{diag}(U_{\cdot x})$
and $Z_1=tG\operatorname{diag}_A(\operatorname{diag}G_0-r)G$,
the inverse rule and It\^o's formula give
\[
 dG=Z_1\,d\tau-\sqrt t\sum_{x\in A}G_{\cdot x}G_{x\cdot}\,d\beta_x.
\]
In either square $B=F,K$ the drift is $-B+B P_A B$ plus an error
of operator norm at most $N^{o(1)}\|\operatorname{diag}G_0-r\|_\infty$,
by Cauchy--Schwarz on rows in \eqref{eq:rowlift}. The coefficients
of $d\beta_x$ are
\[
 Z_{K,x}=-2D_x U D_x,\qquad
 Z_{F,x}=-2\Re(D_x\overline U D_x).
\]
Here $\Re$ is entrywise. Indeed the linear variation of
$|G_{ij}|^2$ is $2\Re(\overline{G_{ij}}\,dG_{ij})$.
Reset jumps cost at most $N^{o(1)}\|\Delta r\|_\infty$.

For the quadratic variations, the first identity in the derivation
of \eqref{eq:rectlift} and Ward give, for all $f$,
\begin{equation}\label{eq:fullliftward}
 t\|Gf\|^2\le N^{o(1)}(f^*\Im G f+t\|f\|^2).
\end{equation}
Indeed the active part is controlled by
$\Im G=tG^*\operatorname{diag}_A(\Im r)G$. Complex symmetry gives
the same estimate for $G^*$. The weighted Schur test with weights
$|U_{ij}|$ on their support and \eqref{eq:rowlift} give
\[
 \|D_i U\|^2\le N^{o(1)}
 \left(t^{-1/2}\max_j\sum_k |U_{jk}|\,|U_{ik}|^2
                +t\|D_i\|^2\right)
 \le N^{o(1)}t^{\delta'/2}.
\]
For $V=U$ or $\overline U$, the $i$-th coordinate of $D_x V D_x z$
is $U_{ix}\sum_j V_{ij}U_{jx}z_j$. By symmetry the vector of these
coordinates over all $x$ is $D_i U (V_{ij}z_j)_j$. Hence
\[
 \sum_{x\in A}\|D_x V D_x z\|^2
 \le \max_i\|D_i U\|^2
      \max_j\sum_i |V_{ij}|^2\,\|z\|^2
 \le N^{o(1)}t^{\delta'/2}\|z\|^2 .
\]
The same bound holds for the entrywise conjugates by conjugating
the input. These matrices are complex symmetric, so this also
controls their adjoints. Averaging with the conjugate for $F$ and
using convexity gives the same order for both matrix bracket rates.
Stop at adapted failures of the row, lag, lift and bracket bounds,
allowing a deterministic small power $N^\xi$ in place of subpower
losses. As $t\le v-s+h=O(N^{-.70})$, the integrated bracket bound is
$O(N^{\xi-.70\delta'/2})$. For small enough $\xi$,
\cite[Lemma 4.5]{YY} bounds both cumulative martingales by a power
error with overwhelming probability. The stopped estimates hold
without stopping on the good events already proved. The integrated
errors and the sum of the reset costs are power small by
\cite[(8.6)--(8.7)]{YY}. No terminal-time profile is put into a
stochastic integral.

At any reset near or below $N^{-.75}$ the active block $F_0$ has
Perron eigenvector $p=\Im r$, with eigenvalue one, and all other
eigenvalues are at most $C(t^{\kappa'}+t L^2)=o(1)$. Indeed, for
$u\perp p$ the inverse quadratic form on the charge
$\operatorname{diag}(p)u$ equals that of $(I-F_0)^\dagger$ on $u$.
Use the sharp upper bound of \cite[(8.3)]{YY} with primed exponents.
All eigenvalues have modulus at most one by Ward. On a reset interval
of logarithmic length $b$ the unperturbed active equation has map
\[
 X\longmapsto e^{-b}X(I-(1-e^{-b})X)^{-1}.
\]
The actual map differs by a power error by the integral equation and
Gronwall on each bounded interval, since the active norms are bounded.
The map contracts all nonleading eigenvalues in modulus by a uniform
factor below one, including negative eigenvalues, and contracts the
signed block $K_0$ since $\|K_0\|\le1/2$ at resets. The lengths are
bounded below, so by eigenvalue perturbation and iteration over
order $\log N$ intervals the active errors
$\|F_0-\Pi\|+\|K_0\|$ are power small by $t=N^{-.81}$ and persist.
Here \eqref{eq:entrylift} and the profile estimate replace the
normalized instantaneous Perron vector by $p_*/\sqrt l$. There is a
reset within a bounded logarithmic distance of $N^{-.75}$ because
$v-s\asymp N^{-.70}$.

For $F_{\cdot A}(I-\Pi)$ and $K_{\cdot A}$ the drift now equals
minus the respective matrix up to power errors, since both full
norms are $\le N^{o(1)}$ by the row bounds.
Variation of constants damps the initial data by $N^{-.06}$ at
$t=N^{-.87}$. The noise term costs at most twice the supremum of
the cumulative increments by integration by parts, with $I-\Pi$
applied afterwards. The parallel part is fixed by
$F_{\cdot A}p=\Im\operatorname{diag}G$ and
$\|F_{\cdot A}p_*-q\|_2\le\sqrt N\,N^{-c}$.
Thus $F_{\cdot A}=q p_*^\top/l+O_\mathrm{op}(N^{-c})$ and
$K_{\cdot A}=O_\mathrm{op}(N^{-c})$. By symmetry the two quadratic
drifts are now $Q$ and zero up to power errors. Integrating once
more up to $N^{-.98}$ and beyond proves \eqref{eq:fullmixing}.

\subsection{Compressing the diagonal drift}

At the endpoint put $S=\Im G,\ S_h=\Im R(E+ih)$ and
$P_h=1_{[E-h,E+h]}(H)$. By the resolvent identity,
$\|R(E+ih)f\|\le C\|Gf\|$. Thus by \eqref{eq:fullliftward},
\begin{equation}\label{eq:physicalcomparison}
 P_h\le 2hS_h\le N^{o(1)}h(S+h I),\qquad
 2h\operatorname{Tr}(S D_b S D_b)=b^\top(F-\Re K)b
\end{equation}
for $D_b=\operatorname{diag}b$ real. The identity follows from
$2(\Im z)^2=|z|^2-\Re(z^2)$. For $D=\operatorname{diag}(g-d_N\mathbf{1})$,
\eqref{eq:profileconcentration} gives power-small $\langle bq\rangle$
for its real and imaginary parts. Apply the positive comparison twice
in the trace, since $D_b S' D_b\ge0$ when $S'\ge0$.
Equation~\eqref{eq:fullmixing} controls the main term by
$(b^\top q)^2/l+N^{-c}\|b\|_2^2$.
The extra terms inside this bound are
$O(h^2\operatorname{Tr}(S D_b^2)+h^3\operatorname{Tr}D_b^2)$.
Using $\operatorname{Tr}S\le N^{1+o(1)}$ and the deterministic
polynomial bound on $D$ on exceptional events gives
\[
 \mathbb E\|P_h D P_h\|_{\mathrm{HS}}^2\le h N^{1-c}.
\]

The scalar shift here is smaller than in \cite[Section 9.3]{YY}.
Condition on all prefixes and the centered Gaussian vector.
The remaining common scalar $\zeta$ is independent of these data
with variance $(v-s)/N\asymp N^{-1.70}$. Let $N^{-1}\le w\le h/2$.
For $0\le b\le h/2$ replace $\zeta$ by
$\zeta'=\zeta-b\operatorname{sgn}\zeta$. The density ratio at
$\zeta,\zeta'$ is at most $\exp(b^2N/(2(v-s)))\le2$ since $a<.005$.
The narrow-window indices at $\zeta$ belong to the $h$-window at
$\zeta'$, and $D$ changes by at most $b/y_0^2$. The squared
Hilbert--Schmidt cost of this change is $O(Nh^2/y_0^4)$.
Average over $b$ and change variables to $\zeta'$ on each half-line.
For any pair of indices in the common eigenbasis, the first
index alone restricts $b$ to length $\le 2w$ for each sign. Thus
\[
 \mathbb E\|P_w D P_w\|_{\mathrm{HS}}^2
 \le C(w/h)\mathbb E\|P_h D P_h\|_{\mathrm{HS}}^2
       +C N h^2/y_0^4 .
\]
Since $N h^2/y_0^4=N^{-1+2a+52\theta}$, for some $\tau_0,c_0>0$
Markov's inequality yields
\begin{equation}\label{eq:shiftdrift}
 \mathbb P\{\|P_{N^{-1+\tau_0}} D P_{N^{-1+\tau_0}}\|>N^{-c_0}\}
 \le N^{-c_0}.
\end{equation}
Here one fixed $a$ suffices, followed by $\tau_0<\min(a/2,c/4)$
and then sufficiently small $c_0$. The argument also works for any
fixed bounded deterministic diagonal with its trace average removed.

\subsection{Fourth powers and relative covariance}

In any real orthonormal basis define the symmetric tensor
\[
 \mathcal D_{ijkl}
 =N\sum_x\psi_i(x)\psi_j(x)\psi_k(x)\psi_l(x)
 -c_N(\delta_{ij}\delta_{kl}+\delta_{ik}\delta_{jl}
                          +\delta_{il}\delta_{jk}),\qquad
 \mathcal V(U)=\langle\mathcal D,U^{\otimes4}\mathcal D\rangle .
\]
The positive operator $U$ is expressed in that basis.
For a spectral projection in the eigenbasis this is the sum of
squared errors over the four indices in its range.

\begin{proposition}\label{prop:relativecov}
With overwhelming probability,
$(Nh)^{-2}\mathcal V(P_h)\le N^{-c(a)}$ for some $c(a)>0$.
The exponent may be taken uniform on compact subintervals of
$0<a<.005$.
\end{proposition}

\begin{proof}
We verify the input and cancellation in the fourth-power argument of
\cite[Proposition 10.1]{YY}. Put $B_*=\|q\|_2^2/l$ and
\[
 I_4=t^2\sum_{ij}|G_{ij}|^4,\qquad J_4=t^2\sum_{ij}(\Im G_{ij})^4.
\]
Throughout $h\le t\le t_1=N^{-1+1.5a}$ the Brownian segment above
is available. In logarithmic time the drift vector of $(I_4,J_4)$
is $-2(I_4,J_4)+(4,3/2)B_*^2$ up to errors
\begin{equation}\label{eq:fourthdrift}
 O(N^{-c})(1+I_4)+N^{o(1)}(Nt)^{1/4}t^{.35\delta'}I_4^{3/4}.
\end{equation}
Indeed, the second-order contractions of the two fourth powers are
\begin{align*}
 &4\operatorname{Tr}(F^2P_A F)+2\Re\operatorname{Tr}(K^*K P_A K),\\
 &\tfrac32\operatorname{Tr}\big((F-\Re K)
                    (F P_A F-\Re(K P_A K))\big).
\end{align*}
This follows by expanding the real quadratic increment along
$-\sqrt t G_{ix}G_{xj}$ and summing over $x\in A$.
In these traces \eqref{eq:fullmixing} allows replacement by $Q,0$
at cost $O(N^{-c})(1+I_4)$, using two Hilbert--Schmidt factors
and $\operatorname{Tr}Q^2=B_*^2=O(1)$ by
\eqref{eq:profileconcentration}. Since $Q P_A Q=Q$, the indicated
main terms follow. The lag contribution is bounded by
$C t^{1/2} I_4^{3/4}(\|Z_1\|_{\max}\|Z_1\|_{\mathrm{HS}})^{1/2}$.
By \eqref{eq:rowlift} and the active lag bound the two norms
are at most $N^{o(1)}t^{.42\delta'}$ times $1,\sqrt{N/t}$,
respectively. The same calculation for a reset uses $t^{.35\delta'}$
and bounds the jumps of both fourth roots by
$N^{o(1)}(Nt)^{1/4}t^{.35\delta'}$ by the triangle inequality.

The sum of the bracket rates is bounded by
$N^{o(1)}t^2\sum_{ij}|G_{ij}|^6$. Indeed the noise coefficients
are bounded by sums of $Ct^{5/2}|(G Y G)_{xx}|$ allowing conjugations,
with $|Y_{ij}|\le |G_{ij}|^3$. Sum squares using the maximal
squared column norm of $G$ and $\|Y G\|_{\mathrm{HS}}^2$.
By \eqref{eq:entrylift} entries larger than twice the power error
are bounded by $2|(G_*)_{ij}|$. Their sixth-power sum is at most
$C N^{1+o(1)}s_*^{-3/2}$ by the \emph{early} fourth-row estimate,
at $s_*\asymp N^{-\theta}$, before consuming the remaining prefix.
Thus multiplication by $t^2$ costs at most
$N^{-1+3a+3\theta/2+o(1)}$. The smaller entries give a power saving
against $I_4$. The resulting bracket bound is $N^{-c}(1+I_4)$.

For completeness put $u=t/h$, $X=u^{-2}I_4$, $Y=u^{-2}J_4$.
Initially $X(t_1)\le N^{-a}N^{1+o(1)}t_1^{1+\delta'}\le N^{-.3a}$.
The factor $u^{-2}$ cancels the linear drift, and
$N^{o(1)}Nt\,t^{1.4\delta'}\le N^{-.16a}u$.
Consequently the scaled drift errors are bounded by
$C N^{-c}(u^{-2}+X)+N^{-.04a}u^{-1/4}X^{3/4}$, and the jumps of
the scaled fourth roots by $N^{-.04a}u^{-1/4}$.
Stop at $X\ge 4C_0+2$, adapted estimate failures or the bracket cap,
where $C_0$ bounds $B_*^2$ on the good event.
The scaled integrated bracket before stopping is
$O(N^{-c})$ since $\int u^{-2}d\tau\le1/2$. Thus the stopped
martingales are power small by \cite[Lemma 4.5]{YY}.
All scaled errors and reset jumps, including a possible first
crossing jump, sum to a power error over $O(\log N)$ steps and
logarithmic time. On the good event the main $X$ drift integrates
to at most $2C_0$ and stopping cannot occur. This comparison uses
$B_*$ only in the pathwise drift bound. Integration for $Y$ gives
\[
 J_4(h)=\tfrac34 B_*^2+O(N^{-c}).
\]

For real positive semidefinite $V$ the tensor contraction expands as
\[
 \mathcal V(V)=N^2\sum_{ij}V_{ij}^4
 -6 c_N N\sum_i (V^2)_{ii}^2
 +3c_N^2(\operatorname{Tr} V^2)^2+6c_N^2\operatorname{Tr}V^4 ,
\]
where the entries on the right are in the site basis. The last
two terms count the three equal and six unequal pairings.
For $V=hS$, $2h\operatorname{diag}(S^2)=(F-\Re K)\mathbf{1}$.
The last term after division by $(Nh)^2$ is $O(N^{o(1)}/(Nh))$
by \eqref{eq:rowlift}. Setting $m=\langle q\rangle$ and
$b=\langle q^2\rangle$, substitution of \eqref{eq:fullmixing}
into the middle two terms gives
\[
 (Nh)^{-2}\mathcal V(h S)=
 \tfrac34 (N/l)^2(b-c_N m^2)^2+O(N^{-c})=O(N^{-c}).
\]
The last equality is \eqref{eq:profileconcentration}.
Replacing $S$ by $S+hI$ preserves the estimate. The normalized
fourth-power sum changes by $O(N^{1+o(1)}h^3)$ and
$2h\operatorname{diag}(S^2)$ by $O(N^{o(1)}h^2)$ entrywise.
Positive order passes to the fourth tensor power by telescoping
one factor at a time. Apply \eqref{eq:physicalcomparison} and
absorb subpower losses. Each strict power margin above is uniform
for $a$ in compact subintervals of the asserted range.
\end{proof}

\section{The microscopic law with Gaussian residuals}\label{sec:aux}

The preceding Brownian continuation was conditional on a stopped
history and used only active sites. We now discard that construction
except for its estimates of the marginal laws. In particular, we do
not condition on the active set. Use a fresh process
\[
 H_t=H_0+\diag(U_x+B_x(t)),\qquad
 v-N^{-.9}\le t\le v ,
\]
where $H_0$ here denotes the deterministic hopping matrix. This has
marginal law $H^{[v-t]}$. Brownian increments on this interval act on
\emph{every} diagonal entry, even those that were terminal in a
construction of a marginal. This distinction is needed both for the
fourth-order tensor and for the scalar part of the final perturbation.

\subsection{From relative to absolute covariance}

\begin{lemma}\label{lem:absolute}
There are constants $e_*,\gamma>0$, with $e_*<\tau_0$, such that
for $h=N^{-1+e_*}$,
\[
 \sup_{v-N^{-.9}/2\le t\le v}
 \E\,\mathcal V\big(P_h(E;H_t)\big)\le N^{-\gamma}.
\]
Here $P_h(E;H_t)$ projects onto the interval $[E-h,E+h]$ and
$\mathcal D$ uses the same $c_N$ from \eqref{eq:profilescalars}
at all times.
\end{lemma}

\begin{proof}
We apply the transport estimates in the proof of
\cite[Proposition 10.2, (10.20)--(10.44)]{YY}. We specify why the
change in the law at the start of that argument is allowed. The
absolute covariance estimate in that proposition concerns an entire
shrinking interval of Brownian times. Its initial estimates cannot be
inferred merely from agreement of the two variances.

First, keep the terminal $c_N,d_N$ throughout. The concentration
estimate \eqref{eq:profileconcentration}, the compression
\eqref{eq:shiftdrift} and Proposition~\ref{prop:relativecov} already
use these constants at each marginal. In the comparison of two
Gaussian suffixes, using the same prefixes and standard normals gives
a maximum change $\prec N^{-.9}v^{-1/2}\le N^{-.55}$, sufficient
even with three powers of $1/y_0$. The corresponding scalar error
need only be smaller than the fixed powers in
\eqref{eq:shiftdrift} and Proposition~\ref{prop:relativecov}, which
may be decreased. In particular let $d_+=d_N,\ d_-=\overline{d_N}$
and put
\[
 D_t(z)=\diag\big((H_t-z)^{-1}_{xx}-d_{\operatorname{sgn}\Im z}\big).
\]
For $|{\Re z}-E|\le\Delta/2$ and
$N^{-1+\epsilon}\le|\Im z|\le N^{-12\theta}$,
Proposition~\ref{prop:profile} gives $\|D_t(z)\|\prec1$.
On compressing to $P_{x_0}$ with $x_0=N^{-1+\tau_0}$,
\eqref{eq:shiftdrift} bounds the norm by $N^{-c_1}$ except with
probability $O(N^{-c_0})$. The gain $c_1>0$ may depend on
$\epsilon>0$ but $c_0$ need not. This gives precisely the input
(10.19) of \cite{YY}. Near the end of the argument choose
$\epsilon<e_*$ so the contours are included. Both $|d_N|$ and
$c_N$ are bounded, and $\Im d_N$ is bounded below.

Second, the evolution used after (10.19) is the same. For a moving
pole $z_t=z+(t_*-t)d_{\operatorname{sgn}\Im z}$, It\^o's formula for
$R=(H_t-z_t)^{-1}$ reads
\[
 dR=R D_t(z_t)R\,dt-\sum_x R e_xe_x^\top R\,dB_x(t).
\]
In particular the quadratic term in a product of two entries uses
the full sum over $x$. Its four eigenvector factors sum to
$(\mathcal D+c_N\mathcal W)/N$ with $\mathcal W$ the sum of the
three delta pairings. This proves the identity required in
\cite[(10.29)--(10.31), (10.38)--(10.39)]{YY}. The tensor is
deterministic in the site basis. All stochastic integrals in that
identity have zero mean by the deterministic polynomial bounds on
resolvents on the contours. No distribution of the starting matrix
enters the identity.

For clarity we trace the remaining estimates and the available time.
Use $0<e_0<\min(.001,\tau_0/10,c_0/100)$ and
$U_t(x)=\sqrt{\mathcal V(P_x(E;H_t))}/(Nx)$.
Proposition~\ref{prop:relativecov} gives
$\E U_t(x)^2\le N^{-\kappa_0}$ for exponents
$\log_N(Nx)\in[e_0/2,e_0]$ with some $0<\kappa_0<e_0/8$.
Indeed $\mathcal V(I)\le C N^3$ deterministically. Fix
$0<e_*<\kappa_0/8$.
On $[e_*,e_0]$ the same proposition gives a common gain $N^{-\beta}$
for $U_t$, using a dyadic grid and monotonicity of $\mathcal V$.
These are (10.24) and its initial expectation bound.
For a shell of radius $x\ge N^{-1+e_*}$ centered at $E$, the rank
and maximal diagonal of its projection are at most $N^{o(1)}Nx$
and $N^{o(1)}x$ with overwhelming probability. Use
Proposition~\ref{prop:profile} on a polynomial grid at a smaller
height and cover the shell, using the trivial bounds at radii above a
fixed constant. Also $\|H_t\|\le N$ with overwhelming probability.
These give the shell hypotheses on pages 59--61 of \cite{YY}.
The bounds concern each deterministic $t$ uniformly, as required
inside the time integrals.

In (10.25) of that paper end the intervals at $v$ in place of the
total Gaussian variance of the original model. Subdivide
$[e_*,e_0/2]$ into $J'$ equal blocks of width less than $\beta/4$.
Each transport needs at most $N^{-1+e_0/2}$ of earlier time,
less than $N^{-.9}/(2J')$ for large $N$. Thus all poles, times and
initial estimates in (10.26)--(10.31) are available. The shell
contractions (10.33)--(10.42) are inequalities for the two tensor
copies, the compression and the shell bounds just checked. In
particular the small-shell gain uses the ratio of radii within one
block and the factor $N^{-\beta}$, while the large-shell estimate
uses the preceding expectation bound. No Gaussian integration in
the prefix variables is involved. Applying (10.43) and its absorption
step, the bound on $\E U_t^2$ extends down one block with exponent
loss $\kappa_0/(2J'+2)$, on deleting $N^{-.9}/(2J')$ of time at
the left end. Hence at $h$ on the final half interval
$\E U_t(h)^2\le N^{-\kappa_0/2}$. Multiplication by $(Nh)^2$
proves the claim as in (10.44).
\end{proof}

\subsection{Reduction to a deformed GOE}

We give the comparison details since the density used for unfolding
is that of the uniform model. Fix $h$ as in Lemma~\ref{lem:absolute}.
Choose $\delta_1>0$ sufficiently small below, put $t=N^{-1+\delta_1}$
and take the background $A=H_{v-t}$. Write
\[
 H_v=A+\Xi,\qquad \Xi=\sqrt t\,\diag(\gamma_x),\qquad
 P=P_h(E;A),\quad Q=I-P,\quad n=\rank P
\]
with independent standard normals $\gamma_x$ independent of $A$.
The following estimates implement \cite[Sections 11.1--11.3]{YY}.

First, let $R_Q=Q(A_Q-E)^{-1}Q$ with the inverse taken on the
orthogonal complement of $P$. For some $\beta_2>0$,
\begin{equation}\label{eq:driftout}
 \|P\diag((R_Q)_{xx})P-(\Re d_N)P\|\le N^{-\beta_2}
\end{equation}
with probability tending to one. Indeed the difference of the
diagonal of $R_Q$ and the real part of the diagonal resolvent at
$E+ih$ is the integral in the site spectral measure, centered at $E$,
of
\[
 k_h(u)=\one_{\{|u|>h\}}/u-u/(u^2+h^2)
\]
with the first term zero at zero. Its variation is $O(1/h)$, its
$L^1$ norm is bounded, and its tail is $O(h^2/|u|^3)$. Convolve the
measure with the Poisson kernel at $a_1=N^{-1+e_*/2}$. A translation
by $y$ of small fixed absolute size in this convolution costs
$O(N^{o(1)}(|y|+a_1)/h+h^2)$ by integrating the variation against
local masses on intervals of radius $|y|$. These masses are
$O(N^{o(1)}(|y|+a_1))$ by the diagonal bound at $a_1$ on a grid.
Larger translations cost $O(1/h)$ and have probability $O(a_1)$.
The error is therefore $O(N^{o(1)}a_1\log N/h+h^2)$. On the
central interval $[-\Delta/2,\Delta/2]$ the smoothed density
is $q_x/\pi+O(N^{-c})$ with overwhelming probability by
Proposition~\ref{prop:profile}. The constant integrates to zero
by oddness and the exterior costs $O(h^2/\Delta^3)$.
Use the same proposition at $h$ and apply \eqref{eq:shiftdrift}
to obtain \eqref{eq:driftout}. Here $a<e_*/20$ in the local law
can be fixed before choosing $\delta_1$.

Put $y_1=N^{-1+e_*/8}$, $Y=|A-E|+y_1 I$,
$W_P=P Y^{-1/2}$, $W_Q=Q|A_Q-E|^{-1/2}Q$, $W=W_P+W_Q$.
Dyadic summation of the local spectral mass bounds gives
$\max_x\|W e_x\|^2\prec1$ and $\Tr W_Q^4\prec N/h$.
Conditionally on $A$, the Gaussian series bound
\cite[Lemma 4.5]{YY} gives
\[
 \|W\Xi W\|\prec\sqrt{t/y_1},\qquad
 \|W_Q\Xi W_Q\|\prec\sqrt{t/h}.
\]
For the first bound the variance matrix is dominated by
$t\max_x\|W e_x\|^2 W^2$, and similarly for the second.
For $|u-E|\le C/N$ define
$\Sigma(u)=P\Xi Q(Q(A+\Xi-u)Q)^{-1} Q\Xi P$
with inverse on $\operatorname{ran}Q$, and $\Sigma_0=P\Xi R_Q\Xi P$.
In the exterior weights the matrix to invert is the sign of $A_Q-E$
plus an error of norm $O_\prec(\sqrt{t/h}+1/(Nh))$. Its inertia
is therefore unchanged and
\[
 \sup_{|u-E|\le C/N}\|W_P(\Sigma(u)-\Sigma_0)W_P\|
     \prec (t/y_1)\sqrt{t/h}.
\]
The conditional mean of $\Sigma_0$ equals $tP\diag((R_Q)_{xx})P$.
The two cross pairings in the conditional second moment give
\[
 \E\big[\|W_P(\Sigma_0-\E[\Sigma_0\mid A])W_P\|_\mathrm{HS}^2\mid A\big]
 \le 2t^2\max_x\|W e_x\|^4\Tr W_Q^4 .
\]
Thus the norm on the left before squaring is at most
$N^\epsilon t\sqrt{N/h}$ with probability tending to one for any
fixed $\epsilon>0$.

Consider the effective matrix $A_P+P\Xi P-t(\Re d_N)P$. As in
\cite[(11.13)--(11.16)]{YY}, its ordered levels and those of $H_v$
match to $o(N^{-1})$ in every fixed window $|u-E|\le C/N$, with
a shift of the index by the number of levels of $A_Q$ below $E$.
Here is the perturbation argument. Interpolate linearly from the
effective matrix to $A_P+P\Xi P-\Sigma(u)$ at each $u$.
Throughout the interpolation the perturbation of $A_P$ sandwiched
by $W_P$ is $o(1)$. Testing an eigenvector $f$ at eigenvalue $u'$
against $\operatorname{sgn}(A_P-E)f$ shows
$\langle f,Yf\rangle\le2(y_1+|u'-E|)$ for unit $f$.
Thus each ordered eigenvalue within $y_1$ of $E$ has speed at most
\[
 tN^{-\beta_2}
 +C N^\epsilon y_1\big(t\sqrt{N/h}+(t/y_1)\sqrt{t/h}\big)
 =o(N^{-1})
\]
if $\delta_1<\min(\beta_2/2,e_*/16)$ and $\epsilon$ is small.
The estimate applies almost everywhere by the variational formula
on the eigenspace, and ordered eigenvalues are Lipschitz. Any branch
passing through $u$ stays in this larger window. Schur inertia thus
bounds the shifted count below $u$ by the two effective counts at
$u\pm o(N^{-1})$, uniformly. Using a slightly enlarged fixed
window gives the stated matching in both directions.

The conditional covariance of $\sqrt{N/t}\,P\Xi P$ in the eigenbasis
of $A_P$ is $\mathcal D+c_N\mathcal W$ restricted to that window.
By Lemma~\ref{lem:absolute}, the Hilbert--Schmidt norm of the error
on symmetric matrices tends to zero in probability. Indeed its
square is at most $\mathcal V(P)$. The comparison covariance acts
by $B\mapsto c_N(2B+\Tr(B)I_n)$, with least eigenvalue at least two.
Whitening by this covariance and diagonalizing shows that the
conditional Gaussian laws approach one another in total variation:
on relative eigenvalues $1+u_i$ with $|u_i|\le1/2$ the product
of their one-dimensional Hellinger affinities is at least
$\exp(-C\sum_i u_i^2)$. We may therefore couple so that with
probability tending to one the effective matrix is
\begin{equation}\label{eq:block}
 A_P-t(\Re d_N)P+\sqrt{c_N t/N}(\sqrt n\,O_n+Z_0 I_n).
\end{equation}
Given $A$, $O_n$ is a GOE with off-diagonal variance $1/n$ and
diagonal variance $2/n$, independent of $Z_0\sim\mathcal N(0,1)$.
This describes the auxiliary variables before conditioning on
coupling success.

\subsection{Unfolding and the Gaussian bulk limit}

Condition only on $A$ and $Z_0$ in \eqref{eq:block}. In the eigenbasis of
$A_P$, on dividing by $h$ and centering at $E$, the matrix becomes
$D+\sqrt T\,O_n-u_0 I$ with
\[
 D_i=(\lambda_i(A_P)-E)/h,\qquad T=c_Ntn/(Nh^2),\qquad
 u_0=(t\Re d_N-\sqrt{c_Nt/N}\,Z_0)/h .
\]
We verify the hypotheses of \cite[Definition 2.1 and Theorem 2.2]{LSY}
as in \cite[Section 11.4]{YY}. Choose $a<\delta_1/8$ now in
Proposition~\ref{prop:profile}. For centers within $h/2$ of $E$ and
radii $N^{-1+\delta_1/3}\le x\le h$, the background count is comparable
to $Nx$ with overwhelming probability. In fact the normalized imaginary
trace at $y=N^{-1+2a}$ is bounded uniformly on a fixed bulk neighborhood
by a polynomial grid and the resolvent derivative bound $y^{-2}$.
This bounds all counts on intervals of radius at least $y$ there by a
constant times $N$ times the radius. To bound a count from below, use
the normalized imaginary trace at height $x/K$ at its center. It is
bounded below by a positive constant by Proposition~\ref{prop:profile}.
The contribution outside the interval is $O(1/K+x)$ by the upper
count summed on dyadic annuli. Take a sufficiently large fixed $K$.
The same argument allows constant factors at the lower radius.
In particular $n\asymp Nh$.

Set $\alpha=\delta_1/e_*<1/16$, $g_0=n^{-1+\alpha/3}$ and
$G_0=n^{-1/8}$. The empirical Poisson average of the $D_i$ is between
fixed positive constants for real part in $[-G_0,G_0]$ and height
in $[g_0,10]$, by the count estimates for heights at most $1/2$
and bounded support for larger heights. We have
\[
 T\asymp n^{-1+\alpha},\quad |u_0|\le n^{-1+\alpha+o(1)},\quad
 g_0 n^{\alpha/5}\ll T\ll (G_0/2)^2 n^{-\alpha/5}.
\]
Here and below we restrict to $|Z_0|\le\log N$. The translated
deformation $D-u_0I$ is therefore regular on the half interval.
The conditional GOE input is still independent of the conditioning
variables. Apply \cite[Theorem 2.2]{LSY} at the origin.

We check explicitly the unfolding factor from this theorem. The
free convolution transform at the origin is the boundary value
of $m=n^{-1}\sum_i(D_i-u_0-i b-Tm)^{-1}$ as $b\downarrow0$.
At $0<b\le T$, put $w=u_0+i b+Tm$. The imaginary part equation gives
$n^{-1}\sum_i|D_i-w|^{-2}\le 1/T$, whence $|Tm|\le\sqrt T$.
Thus $|\Re w|\le G_0$. If $\Im w<g_0$, the Poisson lower bound at
$g_0$ contradicts this squared bound. The Poisson estimates now give
$\Im m\asymp1$, $\Im w\asymp T$ and dyadic summation gives
$|m|\le C\log N$. These estimates persist at the boundary. Indeed,
two different limit points $m_1,m_2$ would give
$1=(T/n)\sum_i(D_i-u_0-Tm_1)^{-1}(D_i-u_0-Tm_2)^{-1}$.
Both factors have mean square modulus $1/T$, so the first must
equal the conjugate of the second, impossible in the upper half-plane.

With $\rho_\mathrm{fc}=\Im m/\pi$ at the boundary, $E+hw$ has imaginary
part comparable to $t$ and real displacement $O(t\log N)$. Omitting
the background levels outside the interval of radius $h$ costs
$O(t/h)$ in normalized imaginary trace by the upper counts. Consequently
\[
 \frac{n\rho_\mathrm{fc}}{Nh}
 =\frac{1}{\pi N}\Im\Tr(A-E-hw)^{-1}+O(t/h)
 =\rho_\lambda(E)+o(1).
\]
The final equality is the trace bound for the auxiliary marginal,
which already uses the density of the uniform model.

\begin{lemma}\label{lem:aux}
The local process of $H^{[0]}$ with the scaling of
Theorem~\ref{thm:main} converges to $\mathcal S_1$.
\end{lemma}

\begin{proof}
The fixed-energy theorem just applied compares smooth compactly
supported tests of every fixed number $k$ of levels to those for a
GOE of size $n$. For ordered distinct sums the normalized marginal
convention in \cite[(2.7)--(2.9)]{LSY} introduces the factor
$n(n-1)\cdots(n-k+1)/n^k$ on both sides. The error tends to zero
uniformly for the regular backgrounds above, by the fixed power
slack and uniform constants. For the GOE itself the process at zero
with scaling $n/\pi$ converges by \cite[Theorem 1]{VV}. The moment
bound of \cite[Theorem 2]{APSSS} for the undeformed GOE gives
$\E (M_J)_k\le(C|J|)^k$ for counts in any rescaled bounded interval
$J$, where $(m)_k=m(m-1)\cdots(m-k+1)$. Hence its factorial moments
converge on compactly supported continuous tests by uniform
integrability, and the same bound holds for the limiting process.
It determines the law, for instance by the absolutely convergent
factorial expansion of the Laplace functional.

In particular the conditional block processes in the free convolution
normalization converge in law on the regular events. To see the
passage from smooth tests, bound local moments at every fixed order by
a smooth nonnegative majorant on a slightly larger interval in each
variable. This gives tightness, uniform integrability and extension
by approximation. Factorial sums on continuous compact tests are
continuous on locally finite point measures, by inclusion-exclusion
from ordinary products. Every subsequential law thus has the same
factorial moments as $\mathcal S_1$ and is determined by them.
This also works along any sequence of regular conditioning data.
The ratio of the two normalizations tends to one and local counts
are tight. The matching following \eqref{eq:driftout} and the coupling
\eqref{eq:block} move levels by $o(1)$ in microscopic units with
probability tending to one, on every fixed compact window enlarged
by one. Thus the same limit holds for the original auxiliary matrix.
\end{proof}

\section{Returning to uniform disorder}\label{sec:replace}

The comparison now concerns the original law. In this step it matters
that the diagonal estimates in Proposition~\ref{prop:profile} were
proved also for nonidentical choices of the suffix distribution.

\begin{lemma}\label{lem:counts}
For either comparison family the rescaled count on a bounded
interval $J$ obeys $\E(M_J)_k\le(C_\lambda |J|)^k$ for all
positive integers $k$.
\end{lemma}
\begin{proof}
At any site, conditional on the minor, the diagonal resolvent entry
is $(V_x-b)^{-1}$ with $\Im b>0$. Its imaginary part integrates to
$\pi$ in $V_x$. Spectral inversion and the uniform site density
bound therefore give a conditional bound $C_\lambda |I|$ for
the spectral mass at the site in any interval $I$ in original units,
by enlarging $I$ before taking the boundary limit. If the count in
$I$ is $M$, the corresponding count in the minor is at least $M-1$
by interlacing. Multiply the diagonal spectral mass by the
$(k-1)$st falling factorial of this minor count, sum over sites and
take expectation. This dominates $\E(M)_k$ and induction on $k$
bounds it by $(N C_\lambda |I|)^k$, also for successive minors.
Rescale and use the positive lower bound on $\rho_\lambda(E)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix a nonnegative smooth compactly supported $f$ on the unfolded line.
Write $\rho=\rho_\lambda(E)$, let $p_b(x)=b/(\pi(x^2+b^2))$ for fixed
$b>0$, and for a matrix $M$ put
\[
 F_b(M)=\sum_j(p_b*f)\big(N\rho(\lambda_j(M)-E)\big)
  =\frac1{\pi N\rho}\int f(u)\Im\Tr
       \left(M-E-\frac{u+ib}{N\rho}\right)^{-1}\,du .
\]
By Lemma~\ref{lem:counts} with $k=1$, the mean absolute error from
using $F_b$ instead of the unsmoothed sum is bounded by
$C_\lambda\|p_b*f-f\|_1$, uniformly in $N$.

Order the sites deterministically and replace their residuals one at
a time. For one step, at site $x$ write the matrix as
$M_0+w e_x e_x^\top$, keeping its prefix inside $M_0$.
Conditionally on $M_0$, the two choices of $w$ have the same first
two moments, $0$ and $v$. We establish bounds on the derivatives of
$\exp(-F_b)$ on $|w|\le r_N=\sqrt v\log N$ outside an exceptional
event of overwhelming smallness depending only on $M_0$.

Here are the details of the uniform-in-$w$ estimate. At the sampled
matrix before replacement, put $z=E+(u+ib)/(N\rho)$ and denote the
resolvent by $R$. For $\epsilon>0$ small,
\[
 \sup_{u\in\supp f}|R_{xx}(z)|\prec N^\epsilon .
\]
In fact the bound at height $y=N^{-1+\epsilon}$ follows from
Proposition~\ref{prop:profile} with $2a<\epsilon$. For the same real
part and $0<\eta\le y$, the spectral theorem gives
\[
 |R_{xx}(\Re z+i\eta)-R_{xx}(\Re z+iy)|
 \le (y/\eta)\Im R_{xx}(\Re z+iy),
\]
by bounding the ratio of the two scalar denominators.
The sampled residual lies inside $[-r_N,r_N]$ with overwhelming
probability. The rank-one formula
$R_{xx}(w')=R_{xx}(w)/(1+(w'-w)R_{xx}(w))$ therefore gives a
bound $2N^{2\epsilon}$ simultaneously for the entire interval of
replacement values. The event of this simultaneous bound is a
function of $M_0$ alone, and the sampled argument proves that its
complement has overwhelming smallness. Thus conditioning does not
discard a part of either residual distribution.

On this event, for $1\le j\le3$ the absolute $j$th derivative
of $\Tr R$ in $w$ is $j!|R_{xx}|^{j-1}|(R^2)_{xx}|$.
The last factor is at most $\Im R_{xx}/\Im z$.
The normalization in $F_b$ cancels the factor $N$ and yields
\[
 \sup_{|w|\le r_N}
 \left|\partial_w^j \exp(-F_b(M_0+w e_xe_x^\top))\right|
 \le C_{b,f,\lambda}N^{2j\epsilon}.
\]
Here $F_b$ is nonnegative. Taylor expansion at zero through order
two now costs $O(N^{6\epsilon}v^{3/2})$ in expectation for each
replacement. Indeed the Gaussian tail outside $r_N$ costs less
than any inverse power even after multiplying by the Taylor
coefficients, and the exceptional event costs at most its probability
for each exponential. All estimates are uniform over the site and
the intermediate laws. Summing gives $O(N^{-.05+6\epsilon})+o(1)$,
which vanishes for $\epsilon<1/120$.
Use Lemma~\ref{lem:aux}, first letting $N$ grow and then letting $b$
decrease to zero, with the uniform smoothing error for both endpoint
laws. This proves convergence of the Laplace functionals, hence
point process convergence. Lemma~\ref{lem:counts} gives the stated
convergence of factorial moment measures by uniform integrability.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:gaps}]
The limiting process is stationary and simple with intensity one
by \cite[Proposition 9, Remark 10 and Corollary 11]{VV}. It has
infinitely many points on either side almost surely by
\cite[Theorems 5 and 13]{VV}. The finite matrices have simple spectrum
almost surely since their independent site laws have densities
and the discriminant is a nonzero polynomial, as seen by taking
widely separated diagonal entries. For a bounded continuous test
of a gap, the sum over starting levels in $J$ is continuous at
each simple configuration with no points on the endpoints and with
a point to the right of $J$. Indeed one can enclose all these
successors in a larger compact interval with empty endpoints.
These conditions hold almost surely in the limit. Use
Lemma~\ref{lem:counts} for uniform integrability. The limit of the
expected sum is $|J|$ times the integral against $\nu$ by stationarity,
and the denominator tends to $|J|$. The straddling gap is likewise
continuous at almost every limiting configuration. To identify
its law, integrate the test of that gap over observation locations
in $[0,1]$ and use stationarity. The intensity measure of pairs
(starting location, gap) is $dx\,\nu(ds)$, so a gap of length $s$
gets weight $\int_\R |[x,x+s]\cap[0,1]|\,dx=s$. This proves the
second assertion.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and/or steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}